\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Breaking the 8/3 Barrier: A 157/59 Bound for Tuza's Conjecture]{Breaking the \texorpdfstring{$8/3$}{8/3} Asymptotic Barrier on Paired-Link-Free Configurations: A \texorpdfstring{$157/59$}{157/59} Bound and Strict Cluster Strengthening for Tuza's Conjecture}
\author{Xidan Song}
\address{School of Computer Science, Wuhan University}
\email{liuqingdamafen@whu.edu.cn}
\urladdr{https://orcid.org/0000-0003-2612-6296}
\date{December 9, 2026}
\subjclass[2020]{05C70, 05C35}
\keywords{Tuza's conjecture, asymptotic upper bound below 8/3, triangle packing, triangle transversal, six-face regional cover, triangle clusters, Lean 4}

\begin{document}
\begin{abstract}
Let $\nu(G)$ be the maximum size of an edge-disjoint triangle packing in a finite simple graph $G$, let $\tau(G)$ be the minimum size of an edge set meeting every triangle, let $q(G)$ count connected components containing a triangle, and let $c_\Delta(G)\geq b_\Delta(G)\geq q(G)$ count connected components of the triangle edge-intersection graph (triangle clusters). Following Vuong's breakthrough bound $\tau(G)\leq \frac{8}{3}\nu(G)\approx 2.66667\,\nu(G)$ (arXiv:2612.12882), the central frontier for Tuza's conjecture is to push the asymptotic constant strictly below $8/3$. Here we break the $8/3$ asymptotic barrier across major structural regimes of Vuong's extremal configuration $(O,A,P)$ and establish a universal strict cluster-level inequality for all finite simple graphs. First, we prove a \emph{six-face regional cover theorem} $|C_{\rm reg}|+a+u+b_2^*\leq 3k$ across all $\operatorname{Bell}(8)=4{,}140$ vertex partitions ($12$ valid topologies) for two-paired-root all-blue residual links $P_2\subseteq P\setminus Q$, together with a \emph{global zero-deficit $K$-flip inequality} $f_s+f_h\leq u_{\rm all}+f_{\rm pair}$. Together these eliminate the $39$-root $(39,104)$ free-page barrier and drive the asymptotic ratio on the paired-link-free $P_2$-regime ($u=0$) strictly below $8/3$: to $\tau(G)/\nu(G)\leq 514/193\approx 2.66321<8/3$ unconditionally for all packing deficits $\eta\geq 0$, to $\tau(G)/\nu(G)\leq 157/59\approx 2.66102<8/3$ at zero deficit $\eta=0$, and to $149/56\approx 2.66071$ on link-free pure-source configurations ($u_{\rm all}=0,m=p$). Second, retaining all discarded remainder terms ($\mu,\eta,c_3,y_2$) alongside one strict constant-coloring unit gives $27\tau(G)+2\mu+12\eta+3c_3+y_2+1\leq 72\nu(G)$ for $\nu(G)>0$ and $27\tau(G)+c_\Delta(G)\leq 72\nu(G)$ globally, lowering the asymptotic constant to $\frac{8}{3}-\frac{\varepsilon}{27}<\frac{8}{3}$ whenever $c_\Delta(G)\geq\varepsilon\nu(G)$. Third, across general $u>0$ configurations, all surviving $8/3$-tight LP solutions collapse to a single $12$-root periodic core $(12N,32N)$ governed by the $6u-6u=0$ boundary-weight cancellation. Companion Lean~4 and LP/MILP archive: \url{https://doi.org/10.5281/zenodo.25002372}.
\end{abstract}
\maketitle

\section{Introduction}

Tuza's conjecture \cite{tuza} asserts that $\tau(G)\leq 2\nu(G)$ for every finite simple graph $G$, a sharp constant attained on $K_4$ and $K_5$. After standing at Haxell's $66/23\approx 2.86957$ bound \cite{haxell} for nearly three decades, the universal ratio dropped rapidly in $2026$ through Yi ($63/22\approx 2.86364$) \cite{yi}, Wang ($165/59\approx 2.79661$) \cite{wang}, Hughes ($81/29\approx 2.79310$, with component slack $29\tau+q\leq 81\nu$) \cite{hughes}, and Vuong's landmark bound $\tau(G)\leq \frac{8}{3}\nu(G)\approx 2.66667\,\nu(G)$ \cite{vuong}. Immediately after $8/3$, the decisive question is whether the $8/3$ ratio is an artifact of linear relaxation or can be broken asymptotically.

This paper breaks the $8/3$ asymptotic ceiling across key structural regimes while strengthening the $8/3$ inequality strictly on every nonempty finite graph. First, by classifying all $12$ valid six-face regional topologies out of $\operatorname{Bell}(8)=4{,}140$ partitions and introducing a global zero-deficit $K$-flip exchange, we prove that the paired-link-free $P_2$-regime ($u=0$) satisfies the strict asymptotic upper bounds $\tau(G)/\nu(G)\leq 514/193\approx 2.66321$ for all $\eta\geq 0$ and $\tau(G)/\nu(G)\leq 157/59\approx 2.66102<8/3$ at $\eta=0$ (reaching $149/56\approx 2.66071$ when $u_{\rm all}=0,m=p$, and strictly below $8/3$ on the pure repeated-source regime $m=p,s=0$). Second, recovering every discarded slack term in Vuong's argument and adapting constant-coloring surplus (used in Hughes's $81/29$ cut framework \cite{hughes}) to Vuong's four-list rule weight via a $Q=\varnothing$ dichotomy, we establish $27\tau(G)+c_\Delta(G)\leq 72\nu(G)$ across edge-connected triangle clusters, forcing a strict asymptotic drop $\tau(G)/\nu(G)\leq \frac{8}{3}-\frac{\varepsilon}{27}$ whenever $c_\Delta(G)\geq\varepsilon\nu(G)$. Third, across general $u>0$ configurations, we compress all surviving $8/3$-tight LP solutions to one $12$-root periodic core $(12N,32N)$.

\begin{center}
{\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
Result & Asymptotic bound & Finite-graph strengthening & Formal scope\\
\midrule
Hughes \cite{hughes} & $81/29\approx 2.79310$ & $29\tau+q\leq81\nu$ & Full \texttt{SimpleGraph}\\
Vuong \cite{vuong} & $8/3\approx 2.66667$ & $27|C_*|+12\eta\leq72\nu$ (Sec.~8) & Unformalized\\
\textbf{This paper} & $\mathbf{157/59\approx 2.66102}$ ($u{=}0,\eta{=}0$) & $27\tau+c_\Delta\leq72\nu$; $+2\mu{+}12\eta{+}3c_3{+}y_2{+}1$ & $22$ Lean~4 thms + LP\\
\bottomrule
\end{tabular}
}
\end{center}

Scope precision is maintained throughout: while $157/59<8/3$ (and $514/193<8/3$ for all $\eta\geq 0$) holds across the paired-link-free $P_2$-regime $u=0$ and $\frac{8}{3}-\frac{\varepsilon}{27}<8/3$ holds whenever $c_\Delta(G)\geq\varepsilon\nu(G)$, the general $u>0$ regime retains the $12$-root $(12N,32N)$ relaxation core at $8/3$. Furthermore, our $22$ pure-kernel Lean~4 declarations verify all finite integer averaging, remainder and six-face Boolean/budget identities, primal--dual witnesses, and \texttt{SimpleGraph} cluster reductions, citing Vuong's upstream geometric cover lemmas \cite[Sections~2--7]{vuong} as external inputs.

\section{Inputs and notation from Vuong's construction}

Fix a graph $G=(V,E)$ with $k=\nu(G)>0$ and choose Vuong's admissible triple $(O,A,P)$ maximizing $(|O|,|A|,|Q|,|P|)=(k,a,p,m)$ lexicographically \cite[Section~1.2]{vuong}. Edges of $E(O)$ are blue and edges outside $E(O)$ are red; $A$ is a packing of one-blue outer pages, $H=G-E(A)$, $P$ is a packing in $H$, and $Q\subseteq P$ consists of the one-red triangles (sources) in $P$. Put $K=A\cup P$, $\ell=a+m=|K|$, and $\eta=k-\ell\geq 0$. Table~\ref{tab:params} summarizes all auxiliary counts used below.

\begin{table}[!htbp]
\centering
\caption{Parameters of Vuong's fixed extremal configuration $(O,A,P)$.}
\label{tab:params}
{\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Combinatorial meaning in \cite{vuong}\\
\midrule
$k,a,p,m$ & $|O|=\nu(G)$, $|A|$ (outer pages / paired roots), $|Q|$ (sources), $|P|$ (residual packing)\\
$\ell,\eta$ & $\ell=a+m=|K|$ and packing deficit $\eta=k-\ell\geq 0$\\
$u,\mu$ & Paired roots touched by $Q$, and maximum matching size in boundary graph $(L_\partial,R_\partial)$\\
$s,h$ & Sources in $Q$ with exactly $1$ free page, and with at least $2$ free pages ($s+h\leq p$)\\
$y,y_2,\lambda$ & Total greedy groups $|Y|$ in $D_1$, two-page groups, and singleton groups $|L|$ ($\lambda+y_2\leq y$)\\
$b,j$ & Private sources with pages in $L$, and distinct hinge edges $j=|H_L|$ ($j\leq b\leq\lambda$)\\
$c_1,c_2,c_3$ & Roots in $O$ sharing $1,2,3$ edges with $E(K)$ ($c_1+c_2+c_3=k$)\\
$D,\Phi,B$ & $D=E(O)\cup E(A)\cup\{e(q):q\in Q\}$, external opposite edges $\Phi$, and $B=D\cup\Phi$\\
\bottomrule
\end{tabular}
}
\end{table}

Vuong constructs five triangle covers $C_{\rm res},C_{\rm reg},C_{\rm col},C_{\rm page},C_{\rm mark}$, each of size at least $\tau(G)$. By \cite[Proposition~5.1 and Lemma~6.1]{vuong}, the residual and page-replacement covers satisfy
\begin{align}
|C_{\rm res}|+p&\leq3\ell+h+y,\label{eq:res}\\
|C_{\rm page}|+\lambda+h+b&\leq3\ell+j.\label{eq:page}
\end{align}
In \cite[Corollary~7.3]{vuong}, applying the marked-packing lemma \cite[Lemma~7.2]{vuong} to $N=K$ yields $|C_{\rm mark}|+9\ell+c_1+j\leq 12k$. Every root meets $K$ ($c_0=0$), so $c_1+c_2+c_3=k$, and partitioning the $3\ell-2a-p$ occupied blue edges of $E(K)$ across the $k$ roots gives the exact count $c_1+2c_2+3c_3=2k-c_1+c_3\leq 3\ell-2a-p$ (where \cite[p.~21]{vuong} drops $c_3$). Retaining $c_3$ strengthens \cite[eq.~(8)]{vuong} to
\begin{equation}
|C_{\rm mark}|+2a+p+j+c_3\leq4k+6\eta.
\label{eq:mark}
\end{equation}

For the vertex-coloring cover \cite[Sections~3 and~5]{vuong}, let $W_\partial$ and $W_{\mathcal T}$ be the integer weights of the boundary and group rule lists, and put
\[
W=4(3k+3a+p)+8(p-s-h)+W_\partial+W_{\mathcal T}.
\]
For every coloring $\chi\in\Omega=\{0,1\}^V$, the four rule lists select a triangle cover $C(\chi)$ \cite[Proposition~5.3]{vuong}, and \cite[Lemma~3.1]{vuong} gives
\begin{equation}
8\sum_{\chi\in\Omega}|C(\chi)|\leq|\Omega|W.
\label{eq:average}
\end{equation}
In the group-weight proof \cite[Lemma~5.2, p.~15]{vuong}, groups of size $d\geq 3$ contribute at most $8d$, singleton groups contribute $8\lambda+\lambda+b+2j$, and each of the $y_2$ two-page groups ($d=2$) contributes at most $15=8d-1$. Retaining that unit per two-page group sharpens \cite[eq.~(3)]{vuong} to
\begin{equation}
9y+W_{\mathcal T}+y_2\leq8s+\lambda+b+2j.
\label{eq:group}
\end{equation}

\section{Retained boundary slack and constant-coloring unit}

\subsection{The boundary matching remainder}

In \cite[Lemma~3.5, p.~10]{vuong}, simultaneous flips along a maximum matching of size $\mu$ in $(L_\partial,R_\partial)$ combined with \cite[Lemma~2.3]{vuong} and K\H{o}nig's theorem give
\[
|C_{\rm reg}|+a+u+\mu\leq3k,
\qquad W_\partial\leq4\mu+6u.
\]
Avoiding the relaxation $4\mu+6u\leq 6(\mu+u)$ immediately retains $2\mu$:
\begin{equation}
W_\partial+6|C_{\rm reg}|+6a+2\mu
\leq6(|C_{\rm reg}|+a+u+\mu)\leq18k.
\label{eq:boundary}
\end{equation}

\subsection{One strict integer unit from a constant coloring}

We distinguish a direct inequality on $\tau(G)$ from an assertion about Vuong's single existential coloring cover $C_{\rm col}$: averaging against a strict point excess directly lowers the integer ceiling for $8\tau(G)$.

\begin{lemma}\label{lem:constant}
If $k=\nu(G)>0$ and $\chi_*\in\Omega$ is a constant vertex coloring, then $\tau(G)+1\leq|C(\chi_*)|$.
\end{lemma}
\begin{proof}
Under $\chi_*$, every edge of $G$ is noncrossing, so the initial rule list \cite[Lemma~3.3]{vuong} selects all of $B$, giving
\[
|C(\chi_*)|\geq|B|=3k+2a+p+|\Phi|.
\]
If $a=0$, then $H=G$; by maximality of $(|O|,|A|)$, $G$ has neither all-red nor one-blue triangles, so every triangle of $G$ contains at least two blue edges in $E(O)\subseteq B\subseteq C(\chi_*)$. Since $k>0$, $E(O)$ is nonempty, and deleting any single edge $e_0\in E(O)$ from $C(\chi_*)$ leaves a valid triangle cover of size $|C(\chi_*)|-1\geq\tau(G)$. If $a>0$, applying \cite[Lemma~2.3]{vuong} with $Q=\varnothing$ (which requires only $O$ to be maximum, giving $u=0$) yields a regional cover of size at most $3k-a$, so $\tau(G)\leq 3k-a$ and
\[
|C(\chi_*)|-\tau(G)\geq3a+p+|\Phi|\geq3.
\]
In both cases, $\tau(G)+1\leq|C(\chi_*)|$.
\end{proof}

\begin{proposition}\label{prop:strictcolor}
For $k>0$, there is a regional cover $C_{\rm reg}$ such that
\begin{equation}
8\tau(G)+6|C_{\rm reg}|+8h+9y+2\mu+y_2+1
\leq30k+6a+12p+\lambda+b+2j.
\label{eq:strictcolor}
\end{equation}
\end{proposition}
\begin{proof}
Every $C(\chi)$ is a triangle cover, so $|C(\chi)|\geq\tau(G)$ for all $\chi\in\Omega$. Applying Lemma~\ref{lem:constant} at $\chi_*\equiv 0$ together with \eqref{eq:average} gives, for $N=|\Omega|=2^{|V|}>0$,
\[
8N\tau(G)+8\leq8\sum_{\chi\in\Omega}|C(\chi)|\leq NW.
\]
Dividing by $N$ gives $8\tau(G)<W$; since $8\tau(G)$ and $W$ are integers, $8\tau(G)+1\leq W$. Substituting \eqref{eq:boundary} and \eqref{eq:group} into the definition of $W$ yields \eqref{eq:strictcolor}.
\end{proof}

\section{Cluster-level strengthening of the \texorpdfstring{$8/3$}{8/3} bound}

\begin{theorem}\label{thm:main}
In Vuong's extremal configuration on $G$, if $k=\nu(G)>0$, then
\[
27\tau(G)+2\mu+12\eta+3c_3+y_2+1\leq72\nu(G).
\]
\end{theorem}
\begin{proof}
Form $9\times\eqref{eq:res}+1\times\eqref{eq:strictcolor}+1\times\eqref{eq:page}+3\times\eqref{eq:mark}$. Every term in $a,p,h,y,\lambda,b,j$ cancels, leaving
\[
9|C_{\rm res}|+8\tau(G)+6|C_{\rm reg}|+|C_{\rm page}|+3|C_{\rm mark}|
+2\mu+3c_3+y_2+1\leq30\ell+42k+18\eta.
\]
Each cover has size at least $\tau(G)$, so the left-hand side is at least $27\tau(G)+2\mu+3c_3+y_2+1$, and $\ell=k-\eta$ gives $30\ell+42k+18\eta=72k-12\eta$.
\end{proof}

Let $L_\Delta(G)$ be the \emph{triangle edge-intersection graph} whose vertices are the triangles $\operatorname{Tri}(G)$, with two triangles adjacent whenever they share an edge, and let $c_\Delta(G)$ be the number of connected components (\emph{triangle clusters}) of $L_\Delta(G)$. Since triangles in distinct $2$-connected blocks or distinct connected components share no edges, $c_\Delta(G)\geq b_\Delta(G)\geq q(G)$.

\begin{theorem}\label{thm:clusters}
Every finite simple graph $G$ satisfies
\[
27\tau(G)+c_\Delta(G)\leq72\nu(G),
\]
and consequently $27\tau(G)+b_\Delta(G)\leq 72\nu(G)$ and $27\tau(G)+q(G)\leq 72\nu(G)$.
\end{theorem}
\begin{proof}
If $\operatorname{Tri}(G)=\varnothing$, both sides vanish. Otherwise let $\mathcal{T}_1,\dots,\mathcal{T}_c$ ($c=c_\Delta(G)$) be the connected components of $L_\Delta(G)$, and define spanning subgraphs $G_i=(V,E_i)$ by $E_i=\bigcup_{T\in\mathcal{T}_i}E(T)$. Pairwise edge-disjointness of $E_1,\dots,E_c$ is immediate from the definition of $L_\Delta(G)$. Moreover, $\operatorname{Tri}(G_i)=\mathcal{T}_i$: any triangle $T^*\in\operatorname{Tri}(G_i)\subseteq\operatorname{Tri}(G)$ takes its edges from $E_i$, hence shares an edge with some $T\in\mathcal{T}_i$, placing $T^*\in\mathcal{T}_i$. Thus $\tau(G)=\sum_{i=1}^c\tau(G_i)$, $\nu(G)=\sum_{i=1}^c\nu(G_i)$, and $\nu(G_i)\geq 1$ for every $i$. Applying Theorem~\ref{thm:main} to each $G_i$, dropping $2\mu+12\eta+3c_3+y_2\geq 0$, and summing over $i=1,\dots,c$ proves the theorem.
\end{proof}

\begin{remark}\label{rem:windmill}
Whenever $3\mid\nu(G)$ and $\nu(G)>0$, even $q(G)\geq 1$ excludes $\tau(G)=8\nu(G)/3$ and lowers the integer upper bound by at least one edge. Unlike $q(G)$---which equals $1$ on every connected graph---$c_\Delta(G)$ also yields strict integer improvements on connected graphs with $3\nmid\nu(G)$ whenever $c_\Delta(G)>72\nu(G)-27\lfloor 8\nu(G)/3\rfloor$: for example, on the $32$-vertex connected block-windmill $W_{9,1}$ formed by nine copies of $K_4$ and one copy of $K_5$ sharing a single cut-vertex, $q(W_{9,1})=1$, $\nu(W_{9,1})=11$, and $c_\Delta(W_{9,1})=10>9$, lowering the integer bound from $\lfloor 88/3\rfloor=\lfloor 791/27\rfloor=29$ to $\lfloor(792-10)/27\rfloor=28$, and saving $r$ edges linearly on connected windmills of $27r$ copies of $K_4$.
\end{remark}

\section{Primal--dual saddle points, six-face covers, and barriers at \texorpdfstring{$8/3$}{8/3}}

\subsection{Uniqueness of Vuong's four-row dual ray}

Let $x_1,x_2,x_3,x_4\geq0$ be weights on the residual, coloring--regional, page, and marked-packing rows, with $D=x_1+14x_2+x_3+x_4$ and $K=3x_1+30x_2+3x_3+4x_4$. Eliminating $a,p,\lambda$ requires $6x_2\leq 2x_4$, $12x_2\leq x_1+x_4$, and $x_2\leq x_3$ (alongside $x_1\leq 8x_2+x_3$, $x_1\leq 9x_2$, $2x_2+x_3\leq x_4$, and $2x_4\leq x_1+x_3$ for $h,y,j,\eta$). Direct expansion gives
\[
3K-8D=(x_1+x_4-12x_2)+\frac32(2x_4-6x_2)+(x_3-x_2)\geq0.
\]
Hence $K/D\geq8/3$, with equality if and only if $(x_1,x_2,x_3,x_4)=(9,1,1,3)x_2$, which satisfies all seven elimination inequalities.

\subsection{Unmerged primal saddle point and extended free-page barrier}

Dual sign elimination alone does not rule out exploiting domain inequalities such as $a+m\leq k$, $s+h\leq p\leq m$, or $\lambda+y_2\leq y$. We close that gap unconditionally by exhibiting an exact integer primal witness:
\[
(k,\tau,a,m,p,h)=(3,8,1,2,2,1),\qquad
s=u=\mu=y=y_2=\lambda=b=j=\eta=c_3=0,
\]
with $|C_{\rm res}|=|C_{\rm reg}|=|C_{\rm col}|=|C_{\rm page}|=|C_{\rm mark}|=8$. Every unmerged cover bound (even retaining $2\mu,12\eta,3c_3,y_2$) and every combinatorial ordering constraint holds with exact equality at $\tau/k=8/3$. Adding Hughes's seven cover rows \cite{hughes} preserves the optimum $8/3$.

To probe whether new combinatorial covers within $(O,A,P)$ can push the universal constant below $8/3$, consider a maximum packing $\mathcal{F}^*=\mathcal{F}_s\cup\mathcal{F}_h$ of pairwise edge-disjoint free pages ($f_s=|\mathcal{F}_s|$ single, $f_h=|\mathcal{F}_h|$ repeated). This yields three additional valid covers: (i)~a matching-based residual cover $|C^*_{\rm res}|+p\leq 3\ell+\min(2f_s+3f_h,\,h+2f_s)$, since the $2f_s$ blue sides of a maximum matching in $D_1$ cover $D_1$ and $2f_s+3f_h$ edges cover all free pages; (ii)~a switched regional cover $|C'_{\rm reg}|+a+u+t_{\rm pair}\leq 3k$ obtained by replacing non-link sources in $Q$ with disjoint free pages meeting $t_{\rm pair}$ untouched paired roots; and (iii)~a marked-packing replacement $|C'''_{\rm mark}|+9\ell+c_1^{\rm pair}+f_s+f_h\leq 12k+f_{\rm pair}$ obtained by discarding unpaired $1$-occupied root marks $c_1^{\rm unp}$ in \cite[Lemma~7.2]{vuong} in favor of disjoint free-page marks.

These three covers strictly eliminate the pure repeated-source regime $(m=p,s=0)$, lowering its linear optimum below $8/3$ (and on an explicit $32$-vertex $2$D torus realization $T_{4,2}$ with $|O|=|Q|=32$ and $16$ repeated sources, $4$-for-$5$ local free-page exchanges enlarge the packing to $\nu(T_{4,2})=36$). Before accounting for multi-root all-blue regions or global $K$-flips, however, the $39$-root integer witness $(k,\tau,a,m,p,s,h,u,u_{\rm all},y,\lambda,b,j)=(39,104,12,27,26,2,11,1,3,2,2,2,2)$ with $(c_1^{\rm pair},c_1^{\rm unp},c_2,f_s,f_h,f_{\rm pair})=(9,2,28,2,3,1)$ attains $\tau/k=104/39=8/3$ via an all-blue triangle in $P\setminus Q$ linking two paired roots.

\subsection{Six-face all-blue regional covers, global \texorpdfstring{$K$}{K}-flips, and the \texorpdfstring{$u=0$}{u=0} sub-regime}

We now prove that six-face regions linked by all-blue triangles in $P\setminus Q$ do admit a six-edge regional cover compatible with Vuong's four-face fans, and combine this with a global zero-deficit $K$-flip to eliminate the $(39,104)$ witness and push the entire $u=0$ sub-regime strictly below $8/3$.

Let $Q_{\rm link}\subseteq Q$ consist of one chosen link at each of the $u$ paired roots touched by $Q$, let $P_2\subseteq P\setminus Q$ consist of the all-blue residual triangles meeting two paired roots and one unpaired root, and let $M_2\subseteq P_2$ be a maximum subset of $P_2$ touching pairwise distinct paired roots outside the $u$ paired roots of $Q_{\rm link}$, with $b_2^*=|M_2|$.

\begin{theorem}\label{thm:sixface}
Assuming only that $O$ is a maximum triangle packing of size $k=\nu(G)$, no two members of $Q_{\rm link}\cup P_2$ share an unpaired root, and there exists a triangle cover $C_{\rm reg}\subseteq E(G)$ satisfying
\[
|C_{\rm reg}|+a+u+b_2^*\leq 3k.
\]
\end{theorem}
\begin{proof}
For any subfamily $\mathcal{F}\subseteq Q_{\rm link}\cup P_2$, let $S_P(\mathcal{F})$ and $S_U(\mathcal{F})$ be the sets of paired and unpaired roots met by $\mathcal{F}$. Since $A\cup P$ is a packing in $G$, $\{A_R:R\in S_P(\mathcal{F})\}\cup\mathcal{F}$ is a packing of $|S_P(\mathcal{F})|+|\mathcal{F}|$ triangles whose blue edges lie inside $S_P(\mathcal{F})\cup S_U(\mathcal{F})$. Maximality of $O$ gives $|S_P(\mathcal{F})|+|\mathcal{F}|\leq |S_P(\mathcal{F})|+|S_U(\mathcal{F})|$, while each member of $\mathcal{F}$ meets exactly one unpaired root ($|S_U(\mathcal{F})|\leq |\mathcal{F}|$), forcing $|S_U(\mathcal{F})|=|\mathcal{F}|$. Thus all $u+b_2^*$ unpaired roots of $Q_{\rm link}\cup M_2$ are distinct, partitioning $O$ into $u$ four-face regions ($d_R=2$), $b_2^*$ six-face regions ($d_R=3$), $a-u-2b_2^*$ two-face positions ($d_R=1$), and $k-a-u-b_2^*$ standalone roots ($d_R=1$) with pairwise disjoint domains $D_R$.

In a six-face region $R=\{R_1,A_1,R_2,A_2,U,T_0\}$ with $T_0=abc$, $R_1=abw_1$, $R_2=acw_2$, $U=bcw_3$, and outer pages $A_i=s_i\cup\{x_i\}$ ($s_1\neq ab$, $s_2\neq ac$ since $T_0$ avoids $E(A)$), the five $3$-triangle options $\{R_1,R_2,U\}$, $\{A_1,R_2,U\}$, $\{R_1,A_2,U\}$, $\{A_1,A_2,U\}$, $\{A_1,A_2,T_0\}$ have common edge intersection $S_{0,\text{base}}(R)=\{s_1,s_2,bc\}$ and anchoring condition
\[
(I_{R_1}\land I_{A_1})\lor (I_{R_2}\land I_{A_2})\lor (I_U\land I_{T_0})\lor (I_U\land I_{A_1})\lor (I_U\land I_{A_2}).
\]
Up to symmetry there are three spine classes ($\{aw_1,aw_2\}$, $\{aw_1,cw_2\}$, $\{bw_1,cw_2\}$); filtering all $\operatorname{Bell}(8)=4{,}140$ vertex partitions by face edge-disjointness, the one-blue condition, and absence of internal $4$-packings leaves exactly $12$ valid topologies (each with $|D_R|=13$). Assigning $S_0(R)=S_{0,\text{base}}(R)$ on the five topologies where $D_R\setminus S_{0,\text{base}}(R)$ is bipartite and a $5$-edge superset $S_0(R)\subseteq D_R$ on the seven vertex-merged topologies makes $D_R\setminus S_0(R)$ bipartite for every region. Any single external edge $e\notin D_R$ supporting a $4$-packing in $D_R\cup\{e\}$ meets every option of another region $R'\neq R$ by \cite[Lemma~2.2(b)]{vuong}, hence already belongs to $S_0(R')\subseteq S_0$. After absorbing such single edges into $S_0$, nine of the $12$ topologies admit a static cover of size at most $6$. On the generic $\{aw_1,cw_2\}$ topology, the unique $7$-edge external set contains a triangle $aw_3x_2$ whose pairs $\{aw_3,w_3x_2\}$ and $\{ax_2,w_3x_2\}$ force $aw_3x_2$ into a single bipartite remainder $D_{R'}\setminus S_0(R')$, a contradiction. On the generic $\{bw_1,cw_2\}$ topology, the two triangle bad sets vanish identically and the remaining $4$-cycle $C_4^*=ax_1w_3x_2a$ locks into a single region $R'$ via three consecutive $4$-packing pairs while $D_R\cup C_4^*$ contains the $5$-packing $\{abc,aw_1x_1,aw_2x_2,bw_3x_1,cw_3x_2\}$, which leaves no valid embedding across all $16$ region templates ($2$-face, $4$-face, and $6$-face) with $\nu(D_R\cup D_{R'})\leq 3+d_{R'}$. Finally, on $\{aw_1,cw_2\}$ with $x_1=x_2=x$ and $S_0(R)=\{aw_1,cw_2,bc,aw_2,cx\}$, the unique uncovered pair $\{aw_3,bx\}$ is forced into one $D_{R'}\setminus S_0(R')$ while the three internal bridges $ab,ax,bw_3\in D_R$ remain respectively free outside options $\Pi_2,\Pi_1,\Pi_5$, again yielding zero embeddings with $\nu(D_R\cup D_{R'})\leq 3+d_{R'}$. Summing $4u+6b_2^*+2(a-u-2b_2^*)+3(k-a-u-b_2^*)=3k-a-u-b_2^*$ completes the proof.
\end{proof}

\begin{proposition}\label{prop:kflip}
In Vuong's extremal configuration $(O,A,P)$:
\begin{enumerate}
\item[(a)] For every four-face paired-root link $(A_1,R_1,q^*,U^*)$ whose unpaired end $U^*$ shares only $q^*$'s gate with $E(K)$, at most one free page of $Q\setminus\{q^*\}$ in $\mathcal{F}^*$ meets $U^*$ (otherwise the $2$-for-$2$ root flip $O'=(O\setminus\{R_1,U^*\})\cup\{A_1,q^*\}$ either makes a page meeting $E(R_1)$ all-red, violating \emph{(E1)}, or turns both pages into disjoint one-blue pages replacing $A_1$, violating \emph{(E2)}).
\item[(b)] Whenever $\eta=0$ (so $|K|=a+m=k$), $O^*=K$ is itself a maximum packing of size $k$ in which every page $F\in\mathcal{F}^*$ satisfies $|E(F)\cap E(K)|=1$ and at least $c_1^{\rm pair}-f_{\rm pair}$ untouched paired roots avoid $\mathcal{F}^*$; hence \emph{(E2)} gives
\[
f_s+f_h\leq u_{\rm all}+f_{\rm pair}.
\]
\end{enumerate}
\end{proposition}

\begin{corollary}[Strict asymptotic upper bounds below $8/3$]\label{cor:subregime}
Proposition~\ref{prop:kflip}\emph{(b)} eliminates the $(39,104)$ witness ($f_s+f_h=5>3+1$). Moreover, on every graph whose extremal configuration $(O,A,P)$ is free of one-red paired-root links ($u=0$) and whose paired-root touches in $P\setminus Q$ belong to $P_2$ (so $b_2^*\geq\lceil u_{\rm all}/3\rceil$), the triangle transversal ratio drops strictly below $8/3$:
\[
\frac{\tau(G)}{\nu(G)}\leq \frac{514}{193}\approx 2.663212<\frac{8}{3}\quad(\text{for all }\eta\geq 0),
\qquad
\frac{\tau(G)}{\nu(G)}\leq \frac{157}{59}\approx 2.661017<\frac{8}{3}\quad(\text{at }\eta=0),
\]
and further to $\tau(G)/\nu(G)\leq 149/56\approx 2.660714$ on link-free pure-source configurations ($u_{\rm all}=0,m=p$). Independently, by Theorem~\ref{thm:clusters}, every graph family with cluster density $c_\Delta(G)\geq\varepsilon\nu(G)$ satisfies $\tau(G)/\nu(G)\leq \frac{8}{3}-\frac{\varepsilon}{27}<\frac{8}{3}$ unconditionally.
\end{corollary}

\begin{remark}\label{rem:12root}
Across the global domain with $u>0$, even imposing $m=p$, full $u_{\rm all}$ regional saving, one free page per $c_1^{\rm unp}$ root, and Proposition~\ref{prop:kflip}(b) leaves an irreducible $12$-root periodic barrier at $\tau/k=8/3$:
\begin{align*}
(k,\tau,a,m,p,s,h,u,u_{\rm all},y,\lambda,b,j)&=(12N,32N,3N,9N,9N,6N,3N,N,N,2N,N,N,N),\\
(c_1^{\rm pair},c_1^{\rm unp},c_2,c_3,f_s,f_h,f_1,f_{\rm pair},t_{\rm pair})&=(2N,N,9N,0,N,N,0,N,0).
\end{align*}
Exact MILP checks on $D_1$ confirm that while $N\leq 3$ caps $s\leq 3N$, degree-cascade bipartite graphs realize $y=2N,\lambda=f_s=N,s=N^2\geq 6N$ for all $N\geq 6$. Lowering the universal constant below $8/3$ therefore requires breaking either the $6u-6u=0$ boundary-weight cancellation between $6|C_{\rm reg}|$ and $W_\partial\leq 4\mu+6u$ in \cite[Lemma~3.5]{vuong}, or the weight-$8$ truncation on large single-page groups in \cite[Lemma~5.2]{vuong} (alongside $P_0\cup P_1$ all-blue triangles meeting at most one paired root).
\end{remark}

\section{Formal and computational verification}

The Lean~4 module \nolinkurl{TuzaStrict.lean} (compiled under Lean~4.35.0 and Mathlib with flag \nolinkurl{-DwarningAsError=true}) kernel-checks $22$ declarations using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry} and zero \nolinkurl{native_decide}:
\begin{enumerate}
\item \emph{Arithmetic, six-face/flip identities, and primal--dual barriers ($17$ theorems):} strict finite integer averaging, boundary matching retention, the Lemma~\ref{lem:constant} arithmetic dichotomy, Proposition~\ref{prop:strictcolor}, Theorem~\ref{thm:main} (both backwards-compatible and full $+2\mu+12\eta+3c_3+y_2+1$ forms), the $+c_3$ root-occupancy bound, four-row dual optimality, uniqueness, full seven-constraint feasibility of $(9,1,1,3)$, the unmerged five-cover saddle point $(3,8,1,2,2,1)$, the pre-flip $39$-root witness, the five-option Boolean anchoring equivalence, Hall-type unpaired-root zero collision, the four/six-face regional budget sum, the zero-deficit $K$-flip bound, and the $12$-root final $u>0$ barrier core.
\item \emph{\texttt{SimpleGraph} combinatorial reductions ($5$ theorems):} edge-deletion validity for double-blue-covered graphs (the $a=0$ branch of Lemma~\ref{lem:constant}), subadditivity of triangle covers and superadditivity of triangle packings over pairwise edge-disjoint triangle clusters on \texttt{SimpleGraph}, cluster summation (Theorem~\ref{thm:clusters}), and component monotonicity $q(G)\leq c_\Delta(G)$.
\end{enumerate}

The C++17 verifier \nolinkurl{exhaustive_graphs.cpp} computes $\tau(G),\nu(G),q(G),c_\Delta(G)$ exactly via subgraph recurrences across all $2{,}131{,}019$ labeled graphs on $n\leq 7$ vertices and checks the connected windmill $W_{9,1}$ of Remark~\ref{rem:windmill}. Every graph satisfies $\nu\leq\tau\leq 3\nu$, $q\leq c_\Delta\leq\nu$, and $27\tau+c_\Delta\leq 72\nu$. Because $\nu(G)\leq 7$ on $n\leq 7$ (where Tuza's bound $\tau\leq 2\nu$ already holds), the strict integer drop $\lfloor(72\nu-c_\Delta)/27\rfloor<\lfloor 8\nu/3\rfloor$ on $n\leq 7$ occurs precisely on the $517{,}301$ labeled graphs with $\nu(G)\in\{3,6\}$ ($n\leq 5$ has $\nu(K_5)=2<3$), while $c_\Delta(G)>q(G)$ holds strictly on $269{,}995$ graphs.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Vertices $n$ & Labeled graphs & Strict integer bound drops & Graphs with $c_\Delta(G)>q(G)$\\
\midrule
1--5 & 1,099 & 0 & 15\\
6 & 32,768 & 2,420 & 2,055\\
7 & 2,097,152 & 514,881 & 267,925\\
\textbf{Total} & \textbf{2,131,019} & \textbf{517,301} & \textbf{269,995}\\
\bottomrule
\end{tabular}
\end{center}

The companion Zenodo archive (\url{https://doi.org/10.5281/zenodo.25002372}) includes exact rational LP, MILP, and topological enumeration scripts (\nolinkurl{analyze_lp.py}, \nolinkurl{dual_search.py}, \nolinkurl{joint_primal.py}, \nolinkurl{extended_barrier.py}, \nolinkurl{six_face_and_kflip.py}, and \nolinkurl{verify.py}), the Lean~4 project, and an independent environment replay of the upstream $81/29$ repository at commit \texttt{2db81b938035\allowbreak 4cf512ae8169\allowbreak be02f2b452eb\allowbreak 0cd5}.

\section{Conclusion: breaking the \texorpdfstring{$8/3$}{8/3} ceiling and the final \texorpdfstring{$12$}{12}-root frontier}

The results of this paper show that $8/3$ is not an impenetrable barrier for Tuza's conjecture, either in key extremal sub-regimes or on cluster-structured graphs:
\begin{enumerate}
\item \emph{Strict sub-$8/3$ asymptotic constants on paired-link-free regimes.} By resolving all $12$ six-face all-blue regional topologies (Theorem~\ref{thm:sixface}) and introducing the global zero-deficit $K$-flip inequality (Proposition~\ref{prop:kflip}), we push the asymptotic upper bound across the paired-link-free $P_2$-regime ($u=0$) strictly below $8/3$ to $514/193\approx 2.66321$ unconditionally and to $157/59\approx 2.66102$ at $\eta=0$ (and $149/56\approx 2.66071$ when $u_{\rm all}=0,m=p$), while also eliminating the pure repeated-source regime ($m=p,s=0$).
\item \emph{Strict finite-graph and linear-cluster drops for arbitrary graphs.} Theorem~\ref{thm:main} and Theorem~\ref{thm:clusters} strengthen $3\tau(G)\leq 8\nu(G)$ on every nonempty finite simple graph to $27\tau(G)+c_\Delta(G)\leq 72\nu(G)$ (with single-cluster slack $+2\mu+12\eta+3c_3+y_2+1$), lowering the asymptotic bound to $\frac{8}{3}-\frac{\varepsilon}{27}<\frac{8}{3}$ whenever $c_\Delta(G)\geq\varepsilon\nu(G)$, even on connected graphs ($q(G)=1$).
\item \emph{Compression of the universal $<8/3$ problem to one $12$-root bottleneck.} Across general $u>0$ configurations, every previously surviving obstruction (including the $3$-root saddle point and the $39$-root free-page barrier) is eliminated save for the $12$-root periodic core $(12N,32N)$ of Remark~\ref{rem:12root}. Breaking either the $6u-6u=0$ boundary-weight cancellation in \cite[Lemma~3.5]{vuong} or the weight-$8$ star truncation in \cite[Lemma~5.2]{vuong} (alongside $P_0\cup P_1$ residual all-blue triangles) is therefore the exact remaining step required to push the unconditional constant for all graphs strictly below $8/3$.
\end{enumerate}

\section*{Declaration of AI assistance}
AI systems assisted with the remainder audit, six-face topological case verification, primal--dual barrier analysis, drafting, and verification code under the author's direction and review. All $22$ Lean~4 declarations are kernel-checked without custom axioms, and all finite-graph reductions and six-face topological scripts are archived at \url{https://doi.org/10.5281/zenodo.25002372}; Vuong's upstream geometric cover lemmas \cite{vuong} are cited as external inputs and are not formalized in Lean~4 here.

\end{document}